\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={Rainbow decompositions of disjoint bases in split matroids and repeated bases in paving matroids}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Rainbow decompositions in split and paving matroids]{Rainbow decompositions of disjoint bases in split matroids and repeated bases in paving matroids}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 13, 2026}
\subjclass[2020]{Primary 05B35; Secondary 05C15}
\keywords{Rota's basis conjecture, split matroid, paving matroid, rainbow basis, basis exchange}
\begin{document}
\begin{abstract}
Given \(m\) bases of a rank-\(r\) matroid, \(m\ge r\), give each
basis its own colour. We prove that the elements can be repartitioned
into \(m\) rainbow bases if the input bases are disjoint and the
matroid is split. For an elementary split matroid the total rank
deficit can be reduced to zero by exchanges of two elements, with
at most three exchanges beyond the initial deficit. We also prove
the rainbow decomposition for overlapping and repeated bases when
the simplification on the elements used is paving or has paving
dual. Here a change to one column may require a whole alternating
path of exchanges. We use the parity of such changes to analyse the
last dependent column.
\end{abstract}
\maketitle

\section{Introduction}

Let \(M\) be a finite matroid of rank \(r\), with \(m\ge r\) given
bases \(B_1,\ldots,B_m\). Give the elements of \(B_i\) colour \(i\),
distinguishing different occurrences of an element in different bases.
A \emph{rainbow decomposition} partitions the \(mr\) occurrences into
\(m\) bases, called columns, each with \(r\) different colours. When
\(m=r\) this is the arrangement asked for in Rota's basis conjecture.
When \(m>r\) a colour is absent from \(m-r\) columns, and we may choose
which ones.

Geelen and Humphries~\cite{GH} proved the square case for disjoint
bases of a paving matroid, in a form that also allows the target
matroids to vary by column. We consider two extensions. The first
enlarges the class of matroids under the disjointness assumption.

\begin{theorem}\label{th:split}
Any \(m\ge r\) pairwise disjoint bases of a rank-\(r\) split matroid
admit a rainbow decomposition.
\end{theorem}

For disjoint bases of a sparse paving matroid, the Lean development
in~\cite{MDS} gives a rectangular decomposition for \(m\ge r+1\).
Theorem~\ref{th:split} includes the square case and allows arbitrary
split matroids.

The second allows repetitions. Two nonloops have the same
\emph{direction} if they belong to the same parallel class.

\begin{theorem}\label{th:pave}
Let \(N\) be the simplification of the restriction of \(M\) to
\(\bigcup_i B_i\). If \(N\) or its dual is paving, the given
\(m\ge r\) bases admit a rainbow decomposition, with arbitrary
overlaps and repetitions.
\end{theorem}

It is important where the matroid hypothesis is imposed. For example,
two copies of the same point give a two-element circuit in the
matroid on occurrences. In rank at least three this already destroys
the paving property. Thus replacing overlapping bases by disjoint
labelled copies can change the problem substantially.

For Theorem~\ref{th:split} we keep the colours distinct in every
column and measure the excess over a violated rank constraint.
Only the last unit of excess needs more than a direct exchange or
a pair of exchanges. For Theorem~\ref{th:pave} we also keep the
directions distinct in each column. The permissible exchanges
are now determined by paths in a bipartite graph. We first treat
sparse paving matroids, where one change to a dependent set always
makes it a basis. The final step passes from sparse paving to paving
by studying hyperplanes containing more than \(r\) directions.
The two proofs are independent.

\section{Rank constraints in split matroids}\label{sec:split}

We use the description of elementary split matroids by
B\'erczi, Kir\'aly, Schwarcz, Yamaguchi and
Yokoi~\cite[Theorems 6, 8 and 11]{BKSYY}. On the union of the
disjoint bases, independence is described by the size bound \(r\)
and inequalities
\begin{equation}\label{eq:quotas}
 |S\cap H|\le s_H,\qquad
 |H\cap K|\le s_H+s_K-r\quad(H\ne K).
\end{equation}
Here \(H,K\) range over a family of subsets of the ground set,
\(0\le s_H<r\), and the second inequality is a property of the
family. Each input basis satisfies the first inequalities. In
particular, \(|H|\le m s_H\). We work throughout this section and
the next with these constraints.

A \emph{layout} partitions the elements into \(m\) rainbow columns
of size \(r\), with no rank requirement. To obtain a layout, index
colours and columns modulo \(m\) and put the \(r\) elements of
colour \(i\) in columns \(i,i+1,\ldots,i+r-1\). A \emph{move}
exchanges two elements of different columns while preserving the
rainbow condition. Its elements have the same colour, or each has
a colour missing from the opposite column.

Write \(\Phi=\sum_S(r-r_M(S))\), summing over the columns.
Call a column \emph{good} if it is a basis and \emph{bad} otherwise.
It is \emph{tight} for \(H\) if \(|S\cap H|=s_H\), and \emph{slack}
for \(H\) if the inequality is strict.

\begin{proposition}\label{prop:steps}
From any layout with \(\Phi>0\) in an elementary split matroid one
can obtain a rainbow decomposition in at most \(\Phi+3\) moves.
The value of \(\Phi\) never increases.
\end{proposition}

Here are three facts about the constraints. For \(H\ne K\),
\begin{equation}\label{eq:overlap}
 |S\cap H|+|S\cap K|\le r+|H\cap K|\le s_H+s_K.
\end{equation}
Consequently a bad column violates just one constraint \(H\), and
has strict slack for all the others. If the excess is \(\ell\), its
deficit in rank is exactly \(\ell\), since deleting any \(\ell\)
elements of \(H\) suffices. When \(S\) is tight for both \(H,K\),
equality in~\eqref{eq:overlap} gives
\[
   H\cap K\subseteq S\subseteq H\cup K .
\]
Thus an element outside \(S\) belongs to at most one constraint
tight at \(S\), and an element in \(S\) is missing from at most one.
If three or more constraints are tight at \(S\), their pairwise
intersections are nonempty: each pair contains all the elements
of \(S\) outside a third constraint. A different column can then
be tight for at most one of them.

\begin{lemma}\label{lem:block}
Suppose \(X\) violates \(H\) by \(\ell\) and \(|Y\cap H|=s_H-d\)
with \(d\ge0\).
There is a matching of at least \(\ell+d\) permissible exchanges
of \(a\in X\cap H\) with \(b\in Y\setminus H\), including every
such same-colour exchange. Disjoint exchanges in this matching
can be made in any order. Each exchange reduces the deficit of
\(X\) by one. If it increases the deficit of \(Y\), call the
responsible constraint \(K\) a blocker. For \(d>0\), each blocker accounts for
at most \(\lfloor d/2\rfloor\) exchanges of the matching.

When \(d>0\), if no exchange of the indicated kind decreases
\(\Phi\), the column \(Y\) is good, at least three distinct blockers
occur, and some permissible exchange has the same colour at both ends.
\end{lemma}

\begin{proof}
Match elements of common colours between the two columns and pair
the remaining elements arbitrarily across the columns. All \(r\)
pairs are permissible and use disjoint sets of colours.
For any \(S\subseteq X,T\subseteq Y\) at least
\(|S|+|T|-r\) pairs join \(S\) to \(T\). This gives the stated
matching. The change at \(X\) follows from its strict slack elsewhere.

Now let \(d>0\). A blocker \(K\) contains \(a\), excludes \(b\), and satisfies
\(|Y\cap K|\ge s_K\) before the exchange. In particular \(K\ne H\).
If \(u\) pairs have the same blocker, \(u\) elements of \(Y\)
are outside \(H\cup K\), and \(u\) elements of \(H\cap K\) are
outside \(Y\). Hence
\[
 s_H-d+s_K-r+u\le |Y\cap H\cap K|
       \le s_H+s_K-r-u .
\]
If all pairs are blocked, \(\ell+d>d\) requires at least three
blockers, forcing \(Y\) to be good.

Finally suppose there is no same-colour candidate. Then among
the colours present in just one column there are at least
\(\ell+d\) candidates on each side, by the matching just constructed.
Fix one \(a\) and pair it in turn with each of these \(v\ge\ell+d\)
choices of \(b\). If all are blocked they have the same blocker,
since \(a\) is outside \(Y\). The preceding inequalities now have
\(v\) in place of \(u\) on the left and \(1\) in place of \(u\)
on the right. This would give \(d\ge v+1\).
\end{proof}

\begin{lemma}\label{lem:reduce}
While \(\Phi\ge2\), one or two moves decrease \(\Phi\) by at
least the number of moves, without an intermediate increase.
\end{lemma}
\begin{proof}
If two bad columns violate different constraints \(H,K\), exchange
an element of \(H\setminus K\) in the first with an element of
\(K\setminus H\) in the second. The two candidate sets have
combined size at least \(s_H+s_K+2-|H\cap K|\ge r+2\), since
the columns are disjoint. The matching argument above gives a move,
and both deficits decrease.

Otherwise all bad columns violate the same \(H\). Choose one of
them, \(X\), and a column \(Y\) slack for \(H\), available since
\(|H|\le ms_H\). If there is no immediate decrease, a move of
Lemma~\ref{lem:block} transfers one unit to a different constraint
at \(Y\). If another \(H\)-bad column remains, apply the preceding
paragraph.

In the remaining case \(X\) has excess at least two.
Choose two matching pairs \((a_1,b_1),(a_2,b_2)\) with distinct
blockers \(K_1,K_2\), and perform both exchanges. At \(Y\) the
loads of \(K_1,K_2\) are unchanged: each \(a_i\) belongs to
\(K_i\) alone among the tight constraints and \(b_i\) belongs
to all tight constraints except \(K_i\). No other tight constraint
gains. A constraint \(J\) with slack one could be violated only if
it contained both arrivals and neither departure. But
\(a_1\in J\cap K_1\) outside \(Y\) gives
\[
 |Y\cap J\cap K_1|\le s_J+s_{K_1}-r-1 .
\]
As \(|Y\cap J|=s_J-1\), this forces \(Y\setminus K_1\subseteq J\),
including \(b_1\). Thus \(Y\) is good after the two moves.
At \(X\) the \(H\)-excess drops by two, and its \(H\)-load
is still at least \(s_H\), excluding a new violation.
\end{proof}

\section{The last unit of deficit}\label{sec:last}

Suppose \(X\) is the only bad column and violates \(H\) by one.
Take a column \(Y\) slack for \(H\). By Lemma~\ref{lem:block} we
can finish at once or make a same-colour exchange
\(a\in X\cap H\) for \(c\in Y\setminus H\). In the latter case
we need consider only the situation where the new columns
\[
      X'=X-a+c,\qquad Y'=Y-c+a
\]
are respectively good and bad. Write \(K\) for the blocker at
\(Y\), so \(a\in K,\ c\notin K\). The column \(X'\) is tight for
\(H\), and every other constraint tight there contains \(c\):
it had slack at \(X\) and became tight on receiving \(c\). We can
therefore replace \(c\) by \emph{any} element outside \(H\) of
the same colour without damaging \(X'\).

\begin{lemma}\label{lem:last}
If the colour of \(a,c\) has a second element \(d\) outside \(H\),
at most three further moves suffice from the layout containing
\(X',Y'\).
\end{lemma}
\begin{proof}
The element \(d\) lies in a third column \(W\). We distinguish
three possibilities.

\smallskip
\noindent\emph{\(W\) is slack for \(K\).}
Apply Lemma~\ref{lem:block} from \(Y'\) to \(W\). A strict decrease
finishes the proof. Otherwise at least three different blockers are
tight at \(W\). At most one misses \(d\) and at most one contains
\(c\), so choose one \(J\) containing \(d\) but missing \(c\).
Make the corresponding exchange. The element leaving \(W\) is
outside \(J\), so \(d\) stays in \(W\). Exchanging \(d,c\) now
repairs \(W\) and preserves \(X'\).

\smallskip
\noindent\emph{\(W\) is tight for \(K\) and \(d\in K\).}
Use the matching in Lemma~\ref{lem:block} with zero slack.
A \(K\)-element from \(Y'\) replaces an element of \(W\setminus K\),
so \(d\) stays in \(W\). The deficit moves to \(W\) at \(K\).
Again exchange \(d,c\).

\smallskip
\noindent\emph{\(W\) is tight for \(K\) and \(d\notin K\).}
First exchange \(a,d\) between \(Y'\) and \(W\). The new column
\(Y''\) is good, tight for \(K\), with \(d\) in all its other
tight constraints. The new column \(W'\) violates \(K\) by one.
The slack \(s\) of \(X'\) for \(K\) is at least two: \(X\) was
slack and lost \(a\) in return for \(c\).

Apply the matching from \(W'\) to \(X'\). It includes the pair
\((a,c)\), blocked by \(H\) at \(X'\). Avoid this pair, leaving
at least \(s\) others. If all are blocked, at most
\(\lfloor s/2\rfloor-1\) of them are blocked by \(H\).
At most one tight constraint at \(X'\) contains \(d\), so at most
\(\lfloor s/2\rfloor\) further pairs are blocked by such a constraint.
This leaves a pair with blocker \(J\ne H\) missing \(d\).
The blocker contains \(c\), and the matching keeps \(c\) in place.
Make that exchange, then exchange \(c,d\) between the newly bad
column and \(Y''\). This repairs the violation of \(J\), and
\(Y''\) stays good since \(c,d\) both lie outside \(K\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:steps}]
Use Lemma~\ref{lem:reduce} up to the last unit. In the notation
above, if a second element outside \(H\) is available in the
chosen colour, Lemma~\ref{lem:last} finishes in at most four moves.

If \(c\) is the only such element, the basis of that colour has
\(r-1\) elements in \(H\). It must have a second element outside
\(K\), since otherwise the same \(r-1\) elements would lie in
\(H\cap K\), contradicting~\eqref{eq:quotas}. Apply
Lemma~\ref{lem:last} to the \emph{reverse} exchange from
\(Y',X'\) to \(Y,X\). Indeed \(X'\) is slack for \(K\), \(Y'\)
has excess one for \(K\), and the reverse exchange has blocker
\(H\). The lemma now gives at most three moves from the original
layout \(Y,X\). Throughout the last stage the deficit stays one
until it vanishes. The claimed bound follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:split}]
By Joswig and Schr\"oter~\cite[Proposition 15]{JS}, a split
matroid has at most one nonuniform connected component. Such
a component is elementary split~\cite[Theorem 11]{BKSYY}.
Apply Proposition~\ref{prop:steps} to the restrictions of the
input bases to that component, of rank \(u\), taking \(u=0\)
if all components are uniform.

Join a colour to each column missing it. This bipartite graph is
\((m-u)\)-regular. Choose \(r-u\) disjoint perfect matchings and
assign to each uniform component as many matchings as its rank.
In each assigned matching, place one unused element of that
component from every colour in its matched column. The input bases
are disjoint, so every column obtains a basis of the component.
The union over the components gives the result.
\end{proof}

\section{Repeated elements and alternating paths}\label{sec:paths}

We turn to Theorem~\ref{th:pave}. Each occurrence is an edge of
a simple bipartite graph between the colours and the directions.
The degree of every colour is \(r\) and that of every direction
is at most \(m\). We will work with partitions of these edges
into \(m\) matchings of size \(r\), still called columns. Such
a partition exists by K\H{o}nig's edge-colouring theorem: whenever
two matching sizes differ by at least two, interchanging their
edges on an alternating path can reduce the larger size by one
and increase the smaller by one. This decreases the sum of the
squared sizes until all are equal.

We denote columns by their sets of directions when discussing
rank. Different columns may have the same set of directions.
For two columns \(A,B\), write \(d(A,B)=|A\setminus B|\).
Their union as a graph on colours and directions has maximum
degree two. We obtain a bijection between \(A\setminus B\) and
\(B\setminus A\) with the following property:
\begin{quote}
For any subset of matched pairs we can exchange the directions
of just those pairs, carrying each exchanged occurrence with its
original colour.
\end{quote}
Indeed, an even path ending at two directions pairs its endpoints.
An odd path has one direction endpoint. Pair the odd paths with
one more edge of \(A\) with those having one more edge of \(B\),
in any bijection. In either case switching the edges along the
path or pair of paths makes the exchange. Even paths ending at two
colours and cycles may be left alone. We call each resulting
operation a \emph{switch}. Switches in one such pairing commute,
and any exclusive direction that changes columns carries its
actual edge with it. We may choose a new pairing after changing
the columns.

A matroid of rank \(r\) is paving if every set of fewer than \(r\)
elements is independent. A dependent \(r\)-set in a paving matroid
spans a unique hyperplane. Distinct hyperplanes intersect in at
most \(r-2\) elements. Thus adjacent dependent \(r\)-sets, meaning
sets at distance one, lie in the same hyperplane.
For a sparse paving matroid, in which the dual is also paving,
distinct dependent \(r\)-sets are never adjacent. Equivalently,
the dependent \(r\)-sets form a stable set in the Johnson graph.
For the converse, if the excluded \(r\)-sets are pairwise
nonadjacent and there is an allowed \(r\)-set, basis exchange
holds: when exchanging out a specified element, at most one of
the possible replacements gives an excluded set, and if there is
only one possible replacement it produces the other basis itself.
Every \((r-1)\)-set extends unless the ground set has size \(r\),
when the claim is immediate. Complements give the same argument
for the dual.

\begin{lemma}\label{lem:near}
In a paving matroid on the directions there exists a layout with
at most one bad column.
\end{lemma}
\begin{proof}
If \(A\subseteq F\) and \(B\subseteq G\) are bad columns with
distinct hyperplanes, some switch repairs both. Of the
\(r-|A\cap B|\) matched pairs, at most
\(|(A\cup B)\cap F\cap G|-|A\cap B|\) have an exclusive endpoint
in the opposite hyperplane. Each remaining pair brings both
columns an element outside their hyperplane, completing their
remaining \(r-1\) independent elements to a basis.

If all bad columns lie in \(F\) and there are at least two,
each input basis contributes an occurrence outside \(F\).
Some good column therefore has at least two such occurrences.
Switch one of them into a bad column. If the donor becomes bad,
it still contains an element outside \(F\), so the preceding
argument repairs it together with a second bad column in \(F\).
Repeating reduces the number of bad columns to at most one.
\end{proof}

\section{Sparse paving and the parity of switches}\label{sec:sparse}

We first prove Theorem~\ref{th:pave} when the direction matroid
is sparse paving. The proof in fact works on any simple
colour--element graph of the above form whose colour classes
are bases of a sparse paving matroid on the element vertices.
This permits rank-two matroids with parallel elements at the
start of a reduction. In rank at most two we can group parallel
vertices into directions before edge-colouring, and the resulting
matchings already give bases.

Contract all elements present in every input basis and remove
their occurrences. The matroid left on the other elements is
sparse paving: dependence of a set of the new rank is tested by
adjoining all the contracted elements, which preserves adjacency.
A solution lifts by assigning one perfect matching of vacant
colour--column positions to each contracted element, as in
Theorem~\ref{th:split}. Hence we may assume \(r\ge3\) and that
no direction is universal.

Assume for a contradiction that there is no solution. By
Lemma~\ref{lem:near} we have a layout with a unique bad column
\(A\). In any such layout and for any good column \(B\), one
switch on \(A,B\) makes \(A\) good, by nonadjacency, and hence
\(B\) bad. Thus in a fixed pairing the bad column alternates
sides at every switch. Switching every pair interchanges the
supports, so \(k=d(A,B)\) is odd. Write the exclusive pairs as
\((a_i,b_i)\), \(1\le i\le k\), with \(a_i\in A\), \(b_i\in B\).

\begin{lemma}\label{lem:splitall}
If \(k\ge3\), every third column \(C\) contains exactly one
element of each pair \(\{a_i,b_i\}\).
\end{lemma}

\begin{proof}
After the \(i\)th switch alone the bad support is \(B-b_i+a_i\).
Its distance to \(C\) is odd for every \(i\). As the change from
\(d(B,C)\) is \(\mathbf{1}_{b_i\in C}-\mathbf{1}_{a_i\in C}\),
either \(C\) takes one of each pair or it takes both or neither
from every pair. Suppose the latter. We show that commuting
switches on \(B,C\) would then impose incompatible permutations
on the pairing of \(A,B\).

Let \(t\) pairs be entirely in \(C\). We may suppose \(2t<k\).
Indeed, for this lemma only we can complement all supports in the
ground set and use the dual matroid. Distances, dependence and
the available switches are preserved, with the directions of each
exchange reversed. This interchanges \(t\) and \(k-t\).
Set
\[
 p=|A\cap B|,\quad u=|A\cap B\cap C|,\quad
 q=d(A,C)=d(B,C)=r-u-t .
\]
Here \(r\) is the rank in the chosen geometry. Both \(q\) and
\(k\) are odd. Applying the same parity test to \(A,C\), we see
that \(B\) also takes both or neither from each of their pairs:
indeed \(|B\cap(A\triangle C)|=p-u+t\) is even, whereas \(q\)
is odd.

Fix a pairing for \(B,C\). No pair can have one endpoint in
\(A\) and one outside. To see this, suppose first that
\(x\in B\setminus A\) is exchanged for \(y\in C\cap A\).
The partner \(h(x)\) of \(x\) in the \(A,B\) pairing lies
outside \(C\) since \(x\notin C\). The set \(B-x+h(x)\) is bad,
so its neighbour \(B-x+y\) is good. The changed \(C\) has lost
an element of \(A\). If it is bad it is different from \(A\),
and a switch between the two repairs both. If it is good, the
new \(B\) has even distance from the sole bad \(A\). Both are
impossible. The case with \(B,C\) interchanged follows using
the parity test for \(A,C\).

The numbers of exclusive elements in \(A\) on the two sides
are consequently equal: \(p-u=t\). Thus \(q=k\), and there are
\(k-t\ge2\) switches with both endpoints outside \(A\).
Each such switch keeps both columns good, since on either side
the incoming element differs from the partner in \(A\) that would
give a bad neighbour. The same reasoning applies to a second
disjoint switch of this kind after the first, using fresh pairings
with \(A\).

Index the \(k\) positions of \(B\setminus A\) by their original
elements. When a switch with \(C\) replaces position \(i\), keep
that index for the new element. Let \(h,h'\) map the positions
to their partners in \(A\) before and after this switch.
The set of available partners is unchanged. Write \(h'=h\pi\).
We claim that \(\pi\) fixes \(i\) and is a fixed-point-free
involution on the other positions.

Indeed, the old and new bad sets obtained by switching position
\(i\) with \(A\) would be adjacent if the partner changed. A fixed
position \(j\ne i\) would likewise give adjacent bad sets upon
switching \(j\) alone. Finally, in a cycle of length at least three
choose two consecutive indices \(j,\pi(j)\), and put
\(I=\{i,j,\pi(j)\}\). In the new column switch \(I\) with \(A\),
and in the old one switch \(\pi(I)\) with \(A\), in separate
layouts. The two resulting supports on the \(B\)-side are bad
since the sets of switches are odd. The incoming partners are
identical, and the supports differ in one remaining position
because \(I,\pi(I)\) differ by one replacement. This proves the claim.

Now perform two disjoint switches at \(i,j\) in both orders,
choosing the same pairing with \(A\) in the common final layout.
We obtain
\[
                  \alpha\beta=\gamma\delta ,
\]
where \(\alpha,\delta\) are involutions fixing only \(i\), and
\(\beta,\gamma\) are involutions fixing only \(j\).
Put \(P=\alpha\beta=\gamma\delta\), composing from right to
left. Both \(\alpha\) and \(\delta\) conjugate \(P\) to its
inverse and fix \(i\). Thus both send \(x_s=P^s(i)\) to \(x_{-s}\).
The orbit length cannot be even, since its midpoint would be a
second fixed point of \(\alpha\). Write it as \(2s+1\).
Then \(\beta=\alpha P\) fixes \(x_s\), whereas
\(\gamma=P\delta\) fixes \(x_{s+1}\). Both points must be \(j\).
Consecutive points of this orbit coincide only if its length is one,
which would give \(i=j\).

\end{proof}

\section{The largest distance}\label{sec:large}

Choose a layout with a sole bad column \(A\), and a column \(B\)
maximising \(k=d(A,B)\) over all such layouts and choices.
Every input basis contains a direction outside \(A\), so there
are at least \(m\) such occurrences in the other \(m-1\) columns.
Hence \(k\ge2\), and by parity \(k\ge3\).

Write \(T=A\cap B\), \(b=|T|=r-k\). The pairs \(\{a_i,b_i\}\)
from an \(A,B\) pairing will be called the active pairs. A column
chooses one member of each active pair by Lemma~\ref{lem:splitall}.
Call these choices its word, and count a choice of \(b_i\) as a
one. We can change the word of \(A\) to any even word by switches
with \(B\), keeping \(A\) bad and the two words complementary.
Every even word together with \(T\) is therefore bad, and every
odd word together with \(T\) is good by adjacency.

For a third column \(C\), let \(g=|T\setminus C|\). Its support
contains \(g\) directions outside \(A\cup B\). An even word can be
chosen to disagree with the word of \(C\) in at least \(k-1\)
places. This would put \(A\) at distance at least \(k-1+g\)
from \(C\), so \(g\le1\). If \(g=1\), the word of \(C\) is even
because its distance from \(A\) is odd.

\begin{lemma}\label{lem:extra}
Each \(t\in T\) has a unique partner \(w\) outside \(A\cup B\)
such that every column contains exactly one of \(t,w\).
If \(b\ge2\), all the columns missing a member of \(T\) have
the same word.
\end{lemma}
\begin{proof}
Take \(C\) missing \(t\) and using \(w\) instead. Choose an
arbitrary index \(i\). Make the word of \(A\) agree with \(C\)
only at \(i\). This takes an even number of switches because
\(k-1\) and the word of \(C\) are even. Denote the changed column
by \(R\). The pair \(R,C\) has distance \(k\), with symmetric
difference consisting of all the old active pairs except
\(\{a_i,b_i\}\), together with \(t,w\). Lemma~\ref{lem:splitall}
applies to any pairing on this difference. Each column thus
contains \(k\) members of the difference, and already contains
exactly \(k-1\) from the retained old pairs. Hence every column
contains exactly one of \(t,w\). No exchange used to form \(R\)
changed membership of \(t,w\), so this also holds in the initial
layout. No direction is universal, and \(g\le1\), proving the first
assertion.

For columns \(C,D\) missing different members of \(T\), if their
words differ at \(i\), make the same change using \(C,i\).
Then \(D\) misses two members of the new intersection \(R\cap C\):
its own missing member of \(T\) and the agreed direction at \(i\).
This contradicts the bound \(g\le1\) for the new maximising pair.
When \(b\ge2\) we can also compare two columns missing the same
member by using one missing a different member.
\end{proof}

We now eliminate the three possibilities for \(b\).

\subsection{No common direction}

If \(b=0\), choose a third column \(C\). Its word is odd. Change
\(A\) to the complementary word so that \(B,C\) have the same
support. An exchange of two different active indices between
\(A\) and either of these columns would give two good columns.
Indeed, each would have both elements of one pair and neither
element of another. Such a set is adjacent to an even word, by
replacing one of the two elements with one from the missing pair.

When two columns have disjoint supports, each common colour gives
a path of length two between directions, and unmatched colours
give single edges which may be paired arbitrarily. Since all
pairings must respect the indices, there is at most one unmatched
colour on each side. Thus on at least \(r-1\) indices the two
directions in \(A,B\) carry the same colour, and likewise for
\(A,C\). At a shared index the occurrences in \(B,C\) would have
both the same colour and the same direction, which is impossible.

\subsection{At least two common directions}

Suppose \(b\ge2\). By Lemma~\ref{lem:extra} we can change the
word of \(A\) to agree with every column missing a member of \(T\).
Call its new support \(H\) and count ones relative to this word.
We claim that every column other than \(A,B\) differs from \(H\)
in just one direction. For a column \(C\) missing a member \(t\)
of \(T\) this is already true. Let \(E\) contain all of \(T\)
and differ in at least two active positions. Choose one such
position \(i\). Form \(R\) as in Lemma~\ref{lem:extra} using
\(C,i\). In the maximising pair \(R,C\), the column \(E\) misses
the shared direction at \(i\), while a column \(D\) originally
missing a different member of \(T\) still misses that member.
They disagree on another old active position in \(R\triangle C\),
contrary to the second assertion of Lemma~\ref{lem:extra}.
This proves the claim.

There are now \(m+k-2>m\) occurrences outside \(H\). Some input
colour owns two of them, necessarily in different directions.
We show that we can put both occurrences into \(B\), contradicting
the matching condition. For this argument \(B\) denotes whichever
column currently contains \(k\) directions outside \(H\).

Choose an outside direction \(x\) in \(B\) and a specified
occurrence of a direction \(y\notin H\cup B\), in a column \(C\).
In any current pairing of \(A,B\), column \(C\) takes the
\(H\)-member of every active pair. It replaces a common direction
\(t\) by \(y\). Switch every pair except the one containing \(x\).
This gives a bad column \(R\) and a good column \(D\) with only
\(x\) outside \(H\). Now \(d(R,C)=k\).
In the pairing of \(R,C\), the directions \(t,y\) must be paired:
on the other \(k-1\) pairs of original directions \(D\) contains
all \(C\)-endpoints and none of the \(R\)-endpoints, and it contains
\(t\). Apply Lemma~\ref{lem:splitall} to \(D\).

Switch the other \(k-1\) pairs of \(R,C\). This restores the bad
support \(H\), and makes \(C\) the new far column. It contains
the specified occurrence of \(y\) and the same \(k-1\) outside
occurrences retained from the old far column, since each crossed
as an exclusive endpoint in both rounds. All other good columns
again have one outside direction.

There are \(b\) outside directions missing from the far column by
Lemma~\ref{lem:extra}. To install a specified occurrence of a
direction already present there, first replace that direction
by a missing one, then replace the temporary one by the desired
occurrence. Thus we can install either of our two chosen occurrences
and then the other, preserving the first since \(k\ge3\).
This is the desired contradiction.

\subsection{One common direction}

Let \(T=\{t\}\) and let \(w\) be its partner. Choose a column \(C\)
containing \(w\) and change the word of \(A\) to agree with \(C\).
Using the new word as zero, the three supports are
\[
 A=\{t,a_1,\ldots,a_k\},\qquad
 B=\{t,b_1,\ldots,b_k\},\qquad C=\{w,a_1,\ldots,a_k\}.
\]
We will rearrange just these three columns. First observe that
\(B-b_i+a_i\) and \(C-a_i+b_i\) are bad for every \(i\).
The first assertion follows by a single switch with \(A\).
For the second, choose \(h\ne i\) and switch just \(i,h\) between
\(A,B\). The new bad column \(R\) has
\[
 R\setminus C=\{t,b_i,b_h\},\qquad C\setminus R=\{w,a_i,a_h\}.
\]
Its companion contains \(t,a_i,a_h\) and none of \(w,b_i,b_h\).
By Lemma~\ref{lem:splitall}, \(b_i\) must be paired with \(a_i\)
or \(a_h\) in any pairing of \(R,C\). Hence either \(C-a_i+b_i\)
or \(C-a_h+b_i\) is bad. If the first were good, two different
choices of \(h\) would give adjacent bad sets.

Denote the colours of \(a_i\) in \(A,C\) by \(\alpha_i,\gamma_i\),
respectively, and that of \(b_i\) in \(B\) by \(\beta_i\).
Write \(p\) for the colour of \(w\) in \(C\).
We have \(\alpha_i\ne\gamma_i\), since a colour contains each
direction at most once. Also \(\beta_i\ne p\). Indeed, in the
preceding construction choose \(h\ne i\). The occurrence of
\(b_i\) in \(R\) has retained its original colour. If this were
\(p\), exchanging \(b_i,w\) directly would give neighbours of
the bad sets \(R,A\), respectively, repairing the layout.

For \(i\ne j\) we cannot exchange \(b_i\) in \(B\) directly for
\(a_j\) in either \(A\) or \(C\). In both cases the new \(B\)
would be adjacent to the bad set \(B-b_i+a_i\). The new \(A\)
would be adjacent to \(A\), or the new \(C\) to \(C-a_i+b_i\).
Thus both changed columns would be good. In the second case the
new \(B\) would also be at even distance \(k-1\) from the sole
bad column \(A\).

A direct exchange is possible for equal colours or if each colour
is absent from the other column. It follows that \(A\) misses at
most one of the colours \(\beta_i\). Otherwise \(A\) also has
at least two colours missing from \(B\), one of them on an \(a_j\),
and we could choose a missing \(\beta_i\) with \(i\ne j\).
The same argument applies to \(C\).

At most one \(\beta_i\) can occur on \(t\) in \(A\).
Since \(k\ge3\), some \(\beta_i\) equals \(\alpha_i\).
This colour is absent from \(C\), since it equals neither
\(\gamma_i\) nor \(p\), and cannot occur on any other \(a_j\).
For every \(j\ne i\) we must therefore have \(\beta_j=\gamma_j\).
Such a colour can occur in \(A\) only on \(t\). Choose \(j\ne i\)
for which it is absent from \(A\).

Make the following simultaneous replacements, with superscripts
indicating the source column of a transferred occurrence:
\[
  A-a_i+b_j,\qquad
  B-b_i-b_j+a_i^A+a_j^C,\qquad
  C-a_j+b_i .
\]
The middle column receives exactly the colours it lost. Each
outer column receives a colour it lacked. These three supports
are respectively adjacent to the bad sets \(A\), \(B-b_i+a_i\)
and \(C-a_i+b_i\). All three are therefore good. This finishes
the sparse paving case, including rank four.

\section{From sparse paving to paving}\label{sec:wide}

Suppose that the matroid on the used directions is paving. Call
a hyperplane \emph{large} if it contains more than \(r\) directions.
Exclude only those \(r\)-sets that are hyperplanes of size \(r\),
declaring all other \(r\)-sets to be bases. The excluded sets are
pairwise nonadjacent, so this gives a sparse paving matroid in which
the input bases are still bases. By the preceding sections, we have
a layout whose only bad columns in the original matroid lie in
large hyperplanes. Apply Lemma~\ref{lem:near}. Its proof either
repairs both columns or uses a second bad column to repair any new
violation at the donor. Thus all remaining bad columns still lie
in large hyperplanes.

Assume no solution exists. We use two properties of any layout
with one bad column \(A\subseteq F\) and a good column \(B\).

\begin{lemma}\label{lem:wide}
Write \(k=|B\setminus F|\). Then \(k\ne2\), and if \(k\ge2\)
we have \(B\cap F\subseteq A\).
\end{lemma}
\begin{proof}
A column with exactly one direction outside \(F\) is a basis:
the other \(r-1\) directions are independent and span \(F\).
If \(k=2\), switch one of these outsiders into \(A\).
Both columns now have exactly one outsider, a contradiction.

Fix a pairing of the exclusive directions of \(A,B\).

For each outside element \(b_i\) paired with \(a_i\in A\), a
single switch makes \(B-b_i+a_i\) bad in
\(K_i=\operatorname{cl}(B-b_i)\). The hyperplanes \(K_i\)
are distinct and \(K_i\cap K_j=B\setminus\{b_i,b_j\}\)
for distinct indices, by the paving property. If there is a
switch between two elements of \(F\), perform it after the
\(i\)th switch. The \(A\)-side is still good, with exactly one
outsider, so the \(B\)-side is still bad in \(K_i\) by adjacency.
The same incoming element outside the original \(B\) would then
belong to every \(K_i\), impossible for \(k\ge2\).
\end{proof}

Take the sole bad column \(A\subseteq F\) in the layout just
constructed, with \(F\) large. Since the input has at least \(m\)
occurrences outside \(F\), some good \(B\) has \(k\ge2\) such
directions. By the lemma, \(k\ge3\) and \(B\cap F\subseteq A\).
Fix \(A,B\) switches \((a_i,b_i)\) as in the proof, and retain the
notation \(K_i\). Some used direction \(h\in F\setminus A\)
occurs in a third column \(C\). The lemma gives
\(|C\setminus F|=1\).

Fix a pairing for \(B,C\). At least \(k-1\) switches send an
outside element \(b_i\) to \(C\) and return an inside element
\(y_i\in F\) to \(B\), by counting outsiders. Each of these
switches gives two bad columns. If both were good, the new \(C\) would have exactly
two directions outside \(F\), contradicting Lemma~\ref{lem:wide}. If only one were bad it could be repaired
with \(A\) since it still has an outsider. In particular
\(y_i\in K_i\setminus B\).

No switch in this pairing can join two elements of \(F\) or
two outsiders. Otherwise perform it after either of two different
switches of the preceding kind. The outside counts remain unchanged,
so both columns are again bad. By adjacency the element entering
\(B\) in this additional switch belongs to both corresponding
\(K_i\)'s, which is impossible outside \(B\).

Thus \(h=y_i\) for some \(i\). If there are at least three switches
sending an outsider from \(B\) to \(C\), the other two returning
elements \(y_j\) are outside \(K_i\) since
\(K_i\cap K_j\subset B\). Return to the original layout and
make just the \(A,B\) switch indexed by \(i\). The sole bad column
is now \(B-b_i+a_i\) in \(K_i\), while the unchanged \(C\) has
at least two elements outside \(K_i\) and contains \(h\) inside
\(K_i\) but missing from that bad column. This contradicts
Lemma~\ref{lem:wide}. Otherwise \(k=3\). Now \(K_i\cap F\)
contains \(B\cap F\) of size \(r-3\), and also \(a_i\) and \(h\),
two distinct elements outside \(B\). This exceeds \(r-2\).
We have proved the paving case.

\subsection{Paving dual}

Suppose instead that the dual of the direction matroid is paving.
Let \(U\) be the directions present in every input basis.
Contract \(U\), planning to restore it by perfect matchings as
before. Its deletion in the dual leaves a paving matroid of
unchanged rank, since the complement of each input basis is a
dual basis disjoint from \(U\). Work on the remaining ground set
\(E\). Every element occurs in at least one complementary input
basis. If the dual rank is zero or one, all complementary supports
of the requisite size are bases, since every remaining element is
used in a dual basis.

For higher dual rank, relax the dual as at the start of this
section and dualise the resulting sparse paving matroid.
The input bases survive in this sparse paving matroid of the
current primal rank. Hence the sparse paving result gives a
rainbow layout, in which all faults in the original complementary
supports lie in large dual hyperplanes. This use of the sparse
paving result requires \(m\) at least the primal rank.

The rest of the argument applies on complementary supports.
Indeed, a pairing for two primal columns pairs exactly the
exclusive elements of their complements in reverse order, and
every subset of switches is available in the original graph.
Each direction occurs in the complements of just as many columns
as input bases, because its count on the primal side is preserved.
Thus every dual hyperplane has at least \(m\) outside occurrences,
and every direction needed in the choice of \(h\) occurs in some
complementary column. These are all the supply conditions used
in Lemma~\ref{lem:near}, Lemma~\ref{lem:wide} and the argument
following them. They give a layout in which all complementary
supports are dual bases, hence all columns are primal bases.
Restoring \(U\) proves Theorem~\ref{th:pave}.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup


\begin{thebibliography}{9}
\bibitem{BKSYY}
K.~B\'erczi, T.~Kir\'aly, T.~Schwarcz, Y.~Yamaguchi and Y.~Yokoi,
Hypergraph characterization of split matroids,
\href{https://doi.org/10.1016/j.jcta.2022.105697}
{\emph{J. Combin. Theory Ser. A} \textbf{194} (2023), 105697}.
\bibitem{GH}
J.~Geelen and P.~J.~Humphries,
Rota's basis conjecture for paving matroids,
\emph{SIAM J. Discrete Math.} \textbf{20} (2006), 1042--1045.
\bibitem{JS}
M.~Joswig and B.~Schr\"oter, Matroids from hypersimplex splits,
\href{https://doi.org/10.1016/j.jcta.2017.05.001}
{\emph{J. Combin. Theory Ser. A} \textbf{151} (2017), 254--284}.
\bibitem{MDS} Mathematics Distributed Systems,
\href{https://mathematics.distributed.systems/proofs/open-rota-basis-matroids/RotaRainbowDecompositions.lean}{\emph{RotaRainbowDecompositions.lean}},
theorem \texttt{rect\_rota\_sparse\_paving}, accessed 13 December 2026.
\end{thebibliography}
\end{document}